\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Long North-East Paths with Few Collinear Vertices},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\numberthis}{\stepcounter{equation}\tag{\theequation}}
\title{Long North-East Paths with Few Collinear Vertices}
\author{Samuel Korsky}
\date{December 12, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent For every $\varepsilon>0$ and all sufficiently large $k$, we construct a north-east lattice path of at least $\exp(k^{2-\varepsilon})$ steps with no $k$ collinear vertices. 
\end{abstract}

\section{Introduction}
\label{sec:intro}

A north-east lattice path starts at the origin and takes steps $(0,1)$ and $(1,0)$. For $k\ge 2$, let $A(k)$ be the largest number of steps in such a path with no $k$ collinear vertices. We count the origin as a vertex, so a path of $N$ steps has $N+1$ vertices.

\begin{theorem}\label{thm:main}
For every $\varepsilon>0$ and all sufficiently large $k$,
\[
 A(k)\ge \exp\!\left(k^{2-\varepsilon}\right).
\]
\end{theorem}

In 1971, Brown~\cite{brown} asked in the \emph{American Mathematical Monthly} whether $A(k)$ is finite for every $k$. Montgomery's solution~\cite{montgomery} appeared the following year. In 1979, Gerver and Ramsey~\cite{gerverramsey} studied the same problem for walks with steps in an arbitrary finite subset of $\mathbb Z^2$.

In a companion paper, Gerver~\cite{gerver} constructed long walks using two linearly independent steps. An invertible linear map takes these steps to the two coordinate vectors. By assembling words in the two steps from copies of a shorter word and its reflection, he obtained
\[
 A(k)\ge \exp\!\left(c(\log k)^2\right)
\]
for some absolute $c>0$ and all sufficiently large $k$.

For small $k$, Shallit~\cite{shallit} found a path of $96$ steps with no six collinear vertices and a path of $260$ steps with no seven collinear vertices. Barnoff and Bright~\cite{barnoffbright} used a satisfiability solver to extend the latter bound to $327$ steps and to enumerate, up to symmetry, all paths avoiding $k$ collinear vertices for $k\le 6$.

In earlier work~\cite{earlier} Korsky proved $A(k)\ge\exp(c k^{1/3})$ for some $c>0$ by adding independent random contributions to the slope on dyadic intervals. In the same paper he obtained the almost matching upper bound $\log A(k)\le(2/e+o(1))\cdot(k-1)^2$. Here we keep the endpoints of each interval fixed and randomize the position of a short segment inside it. This lets us control how many new intersections with a given line are introduced at each stage.

\section{The construction}
\label{sec:construction}

If $S_t$ counts the north steps among the first $t$ steps, then the vertex at time $t$ is $(t-S_t,S_t)$. The map $(t,y)\mapsto(t-y,y)$ is invertible and linear. Thus it suffices to find integers $S_0,\ldots,S_T$ with successive differences zero or one for which few points $(t,S_t)$ lie on any line. We can always subtract $S_0$ from every height. We first construct a polygonal graph $H$ and round it at the end.

Consider a segment of positive slope $x$ on an interval of length $a$. We want most of the new graph to have slope $v>x$. We can do this by giving it slope $-v$ on one interval of length
\[
 w=\frac{v-x}{2v}\cdot a
\]
and slope $v$ elsewhere, since $v(a-w)-vw=xa$. We call the short interval a \emph{reversal}. Its position is free. We use the same rule for negative slopes by reflection.

To count intersections with a line of slope $r$, we count the crossings of a level by $H(t)-rt$. If the slopes on an interval are all greater than $r$ or all less than $r$, then $H(t)-rt$ is monotone there. Any change preserving this property and the endpoints leaves the crossing count unchanged. When a reversal does introduce crossings, it adds one in each direction. We can estimate the probability of this happening by measuring the interval of possible positions of the reversal.

We increase $v$ by about one at each of $m$ stages. At each stage we insert a smaller copy of the construction on every new segment, using slopes close to that of the segment. For a fixed $r$ there is at most one stage at which these insertions can affect the crossing count. This is why we can insert a whole construction at \emph{every} stage.

The smaller copy has about $\sqrt m$ stages, up to logarithmic factors. To see where the exponent comes from, suppose that a construction with $m$ stages gives logarithmic length of order $m^p$. Inserting the smaller construction at each stage then gives logarithmic length of order $m(\sqrt m)^p$, ignoring logarithmic factors. Starting with $p=1$, this gives $3/2,7/4,15/8,\ldots$.

Fix a large integer $n$ and put $g=\lceil\sqrt{\log n}\rceil$. All logarithms are natural. A copy of size $m$ replaces a segment of slope $c$ by a graph with the same endpoints. Its slopes will be within $W/2$ of $c$, where
\[
 W=\left(\frac mn\right)^2,\qquad \kappa=\frac{W}{8m}=\frac{m}{8n^2}.
\]
We measure slopes relative to $c$ in units of $\kappa$. The initial copy has $m=n$ and $c=1/2$. If $m<g^6$, we leave the segment straight. Otherwise each smaller copy has size $m'$ and width $W'$ given by
\[
 m'=\left\lfloor\sqrt{\frac{m}{8g}}\right\rfloor,\qquad W'=\left(\frac{m'}n\right)^2,\qquad
 \frac{\kappa}{4g}\le W'\le\frac{\kappa}{g}.
 \numberthis\label{eq:size}
\]

For $0\le i\le m$ choose $v_i\in[m+i,m+i+1/4]$ so that
\[
 \left|v_i-\frac{|r-c|}{\kappa}\right|\ge\frac2g
 \quad\text{for every reduced }r=p/q\in[0,1]\text{ with }q\le n/\sqrt m.
 \numberthis\label{eq:avoid}
\]
Indeed, two distinct such rationals differ by at least $m/n^2=8\kappa$. On each side of $c$ at most one rational excludes any choices, and it excludes length at most $4/g$. We take the leftmost allowed value. The point of \eqref{eq:avoid} is that a line nearly parallel to one of the new segments must have large denominator.

We now specify the lengths. At the end of each stage we have a partition into intervals, called \emph{tiles}, on which the graph is linear. Adjacent tiles may have the same slope. A collection of tiles has scale $L$ if their lengths lie in $[L,2L]$. Each subdivision is retained at all later stages. Define
\[
 D_m=1\quad(m<g^6),\qquad D_m=2(100mD_{m'})^m\quad(m\ge g^6).
\]
A copy starts with a segment of length $b\ell$, where $b\ge1$, and finishes with tiles of scale $\ell/D_m$. The factor $b$ allows us to give segments of different lengths the same final scale. At the start $b=1$. If $m<g^6$ we simply divide the segment into $\lfloor b\rfloor$ equal tiles.

For $m\ge g^6$ we call the initial division stage zero. Start with two halves of slopes $c+\kappa v_0$ and $c-\kappa v_0$, of scale $L_0=b\ell/2$. At stage $i$, $1\le i\le m$, put $L=L_{i-1}$ and $v=v_i$. On a tile of length $a\in[L,2L]$ the old slope has the form $c+s\kappa x$, where $s\in\{1,-1\}$ and $|x-v_{i-1}|\le 1/g$. Take slope $c+s\kappa v$ except on $[X,X+w]$, measured from the start of the tile, where we take slope $c-s\kappa v$. Use
\[
 w=\frac{(v-x)a}{2v},\qquad X\ \text{uniform on }\ [a/g,a-w-a/g].
 \numberthis\label{eq:rule}
\]
We choose the starts independently and then impose the conditions in Section~\ref{sec:crossings}.

On each of the three segments insert a copy of size $m'$ centred at the slope of that segment. Give all three copies the same parameter
\[
 \ell'=\frac{L}{100m b^{1/m}}.
\]
The scale after stage $i$ is therefore $L_i=\ell'/D_{m'}$. The factors $b^{1/m}$ cancel the original $b$ after $m$ stages, giving $L_m=\ell/D_m$ as claimed.

The slopes $c\pm\kappa v_i$ are within $W/3$ of $c$. By \eqref{eq:size} the smaller copies change them by at most $W'/2\le\kappa/(2g)$, proving the width assertion by induction and justifying the assumption on $x$. In the initial copy $\kappa=1/(8n)$ and $v_i\le 2n+1/4$, so all slopes lie in $[1/5,4/5]$.

Since $3/4\le v_i-v_{i-1}\le5/4$, we have $L/(10m)\le w\le 2L/m$. Thus all three lengths lie in $[L/(10m),2L]$. Dividing them by $\ell'$ shows inductively that the new factors $b$ lie in $[1,400m]$, since $b\le400n$ implies $b^{1/m}\le2$ for $m\ge g^6$. Finally, each stage changes heights by $O(\kappa L)$. Indeed $v-x=O(1)$ and $vw=O(L)$ in \eqref{eq:rule}, and the insertions change heights by at most $2W'L$.

Put $M=n^2$ and take the initial interval to be $[0,T]$ with $T=MD_n$, so that the final scale is $M$. We start the graph at height zero. We have
\[
 n^2\exp\!\left(-O((\log g)^2)\right)\le\log T\ll n^2.
 \numberthis\label{eq:length}
\]
Indeed, in the recurrence for $(\log D_m)/m^2$ the coefficient of $(\log D_{m'})/(m')^2$ lies between $1/(32g)$ and $1/(8g)$, and the added term is $\log(100m)/m+(\log 2)/m^2$. There are $O(\log g)$ generations since $m'\le\sqrt m$. The last size with $m\ge g^6$ is at most $g^{14}$ by \eqref{eq:size}. Keeping just the added term at this size gives the first inequality, and a geometric sum gives the second.

\section{The random choices}
\label{sec:choices}

We use the Lov\'asz local lemma~\cite{local}, tracking how conditioning affects a few variables as in~\cite{conditional}. The label $q$ will be the denominator of a slope.

\begin{lemma}\label{lem:local}
Let a finite family of bad events be determined by independent random variables. Each event has a positive integer label $q$ and depends on at most $n^{12}$ variables. Its probability is at most $(nq)^{-100}$. For each $q$, each variable occurs in at most $n^{12}q^2$ events with that label. For all sufficiently large $n$ the probability of avoiding all the bad events is positive. Conditioning on their avoidance increases the probability of any event on $s$ specified variables by a factor of at most $\exp(s/n^{40})$.
\end{lemma}

\begin{proof}
Give an event $A$ of label $q$ weight $x_A=(nq)^{-80}$. The sum of weights incident to a variable is at most $\sum_{q\ge1}n^{12}q^2(nq)^{-80}<n^{-60}$. Two events are neighbours if they share a variable. The neighbours of any event have total weight less than $1/4$.

By induction on the number of events avoided, the probability of $A$ given avoidance of any set of other events is at most $x_A$. First avoid the nonneighbours in the set. This leaves the probability of $A$ unchanged. If there are neighbours to avoid, the chain rule and induction give conditional probability at least $\prod_{B\sim A}(1-x_B)\ge3/4$ of avoiding them. This proves the induction and positivity. The same argument for an event on $s$ variables gives a factor of at most $\prod_B(1-x_B)^{-1}$, where the product is over bad events using one of those variables. This is at most $\exp(2s n^{-60})$.
\end{proof}

We choose the reversals simultaneously in all copies at the same position in the recursion. Each such choice is a \emph{round}. For instance, the first round chooses the two reversals in the initial copy and the second chooses the first reversals in all six smaller copies. We finish the smaller copies before the next stage of the initial copy.

We add a small perturbation after each round. The integer points on a line of reduced slope $p/q$ are spaced $q$ apart horizontally. For large $q$ we will use a perturbation at a scale just below $q$ to give each of these points its own random variable.

Let $\lambda$ be the input scale of a round computed by setting every factor $b$ equal to one. These scales start at $T/2$ and end at $M$, counting the output scale as one extra term. In passing to the next round we divide by $100m$, and by a further factor of two if the next round starts a smaller copy with two halves. Thus consecutive ratios are between $2$ and $200n$, and there are $O(n^2)$ rounds by \eqref{eq:length}. At each round all input tile lengths lie in
\[
 [\lambda,n^{O(\log g)}\lambda].
 \numberthis\label{eq:scales}
\]
Indeed at the start of stage $i$ the factor from the current copy is $b^{1-(i-1)/m}$. There are only $O(\log g)$ nested copies and each factor is at most $400n$.

After each round take independent uniform values in $[-n^{-100}\lambda,n^{-100}\lambda]$ on the mesh $\lambda\mathbb Z$ covering $[0,T]$ and interpolate linearly. Write $E$ for the sum of these functions, keeping it separate from $H$. At the start of a round the unchosen terms have total absolute value at most $2n^{-100}\lambda$. Each term has Lipschitz constant at most $2n^{-100}$, so $E$ has Lipschitz constant at most $n^{-90}$.

\section{Counting intersections}
\label{sec:crossings}

Fix a reduced slope $r=p/q\in[0,1]$ with $q\le T$. We want to count tiles meeting a strip about a line of slope $r$. For small $q$ we can afford a factor of $q$, since only one integer time in every $q$ can give a point on the line. Put
\[
 q_*=\min(q,n^2+n\log q),\qquad Q_m=\max(1,mq_*/n).
\]
Thus $q_*=q$ for $q\le n^2$, while $q_*\ll n^3$ even for $q=T$ by \eqref{eq:length}. Also $\log(nq)\ll g^2Q_m$, since $q/n\ge\log q$ for $q>n^2$.

In a copy of size $m\ge g^6$ write $Q=Q_m$ and put
\[
 R=\frac{|r-c|}{\kappa},\qquad z_i=v_i-R.
\]
Divide $H(t)+E(t)-rt$ by $\kappa$, changing its sign if $r<c$. We call the resulting function the projection. In these units the two slopes at stage $i$ before insertion of the smaller copies are $z_i$ and $-v_i-R$, apart from the perturbation. The insertions and perturbation together change each slope by at most $2/g$.

Let $j$ minimize $|z_j|$ over $0\le j\le m$. Since successive $v_i$ differ by at least $3/4$, we have $z_i\le-3/8$ for $i<j$ and $z_i\ge3/8$ for $i>j$. For $i<j$ the whole projection is decreasing with slope of magnitude at least $1/4$. For $i>j$ the projection is monotone on each of the three segments of a replacement, even after the smaller copies are inserted. Only at stage $j$ can the smaller copies change the crossing count.

For $i>j$ let $U_i$ be the least number such that at the end of stage $i$ every level has at most $U_i$ upward crossings and at most $U_i$ downward crossings, for every choice of the remaining terms of $E$. In counting crossings we exclude levels through vertices. We can also avoid the vertices of any finite number of intermediate graphs by moving the level slightly.

The next lemma shows why, once $z_i$ is large, we should keep track of the ratio $U_i/z_i$.

\begin{lemma}\label{lem:step}
At stage $i$ write $\Delta=v_i-v_{i-1}$. We can condition the starts in a round as in Lemma~\ref{lem:local} so that
\[
 U_i\le \left(1+\left(1+\frac Cg\right)\cdot\frac{\Delta}{z_i}\right)U_{i-1}+g^4 Q
 \numberthis\label{eq:step}
\]
simultaneously in all copies and directions in that round for which $i\ge j+2$, $z_i\ge100g$ and $U_{i-1}\le n^6$. Here $C$ is an absolute constant.
\end{lemma}

\begin{proof}
Write $v=v_i$, $z=z_i$, $L=L_{i-1}$ and $U=U_{i-1}$. Compare the old and new projections using the same $E$. At any given level, each of the two crossing counts increases by exactly the number of reversals crossing that level. Indeed the two outside segments have the old orientation, the reversal has the opposite orientation, and the difference between upward and downward crossings on the tile is fixed by its endpoints.

Partition the projected axis into intervals of length $L/g$ and fix one such interval $I$. On each tile replace $E$ by the value of its known part at the left endpoint. Count a hit if the reversal now meets $I$ enlarged by $L/g$ at each end. This counts every reversal crossing any level in $I$. Indeed the error is at most $(2n^{-90}L+2n^{-100}\lambda)/\kappa<L/g$, and the smaller copies preserve the endpoints and monotonicity of the projected reversal.

Reflect the projection on a tile if necessary so that the old projection is increasing. Write $u,u'$ for the magnitudes of the forward and reverse slopes in the test. They are $v-R$ and $v+R$ in some order. Relative to the start of the tile the reversed interval projects onto $[uX-u'w,uX]$. Hence the probability of a hit is at most
\[
 \frac{u'w+3L/g}{u(a-w-2a/g)}
 \le \frac{\Delta}{z}\cdot\left(\frac{u'}{2v}+O(1/g)\right).
 \numberthis\label{eq:prob}
\]
Here $u\ge z$, $w/a=(\Delta+O(1/g))/(2v)$ and $\Delta\ge3/4$.

By \eqref{eq:rule} the image of the reversal lies between the projected endpoints at distance at least $ua/g-u'w\ge 100a-2a$ from both, since $u\ge100g$ and $u'\le 2v$. Thus even allowing for the enlargement and the error, a tile capable of a hit must cross the midpoint of $I$ in the old projection. There are at most $U$ such tiles of each orientation, taking a nearby level if necessary.

Let $Z$ count the hits for $I$ and write $\mu$ for its mean before conditioning. The two values of $u'/(2v)$ in \eqref{eq:prob} are $(v+R)/(2v)$ and $(v-R)/(2v)$. Their sum is one, so
\[
 \mu\le (1+O(1/g))\cdot\frac{\Delta}{z}\cdot U.
\]

Declare the event $Z>(1+1/g)\mu+g^4 Q$ bad, with label $q$. The hits are independent across the tiles. Since $e^{1/g}-1\le1/g+1/g^2$, we have
\[
 \mathbb E\left[ e^{Z/g} \right]\le\exp\!\big(\mu(e^{1/g}-1)\big),\qquad
 \mathbb P\big(Z>(1+1/g)\mu+g^4Q\big)\le e^{-g^3Q}\le(nq)^{-100}.
\]
For each direction only finitely many intervals are in reach. Each event uses at most $2U\le 2n^6$ starts. Conversely a start affects $O(mg)$ intervals per direction since the projected length of a tile is $O(mL)$. There are at most $2q$ directions of denominator $q$, and each start belongs to just one copy in this round. We may therefore condition on avoiding all the bad events by Lemma~\ref{lem:local}. Adding the resulting bound on $Z$ to $U$ proves \eqref{eq:step}.
\end{proof}

To allow a loss of $\exp(O(g))$ per generation, fix a large absolute constant $C_0$ and put
\[
 F_m=e^{C_0g}\quad(m<g^6),\qquad F_m=e^{C_0g}F_{m'}\quad(m\ge g^6).
\]
There are $O(\log g)$ generations, so $F_m=\exp(O(g\log g))=n^{o(1)}$.

\begin{lemma}\label{lem:strip}
Apply Lemma~\ref{lem:step} in every round. In any copy of size $m$, let $L$ be the scale at the end of any stage, including stage zero, and let $H$ be the polygon at that stage. For every $r$ as above and every real $y$, at most $F_m mQ_m$ tiles contain a point satisfying
\[
 |H(t)+E(t)-rt-y|\le WL.
 \numberthis\label{eq:strip}
\]
This also holds at the end of a copy with no stages. The estimate is uniform over all choices of the remaining terms of $E$.
\end{lemma}

\begin{proof}
We argue by induction on the size and, within a copy, in order of the stages. A copy with no stages has at most $400g^{14}$ tiles, by the bound on the last size before stopping. This is less than $F_m$ for large $n$. Now fix a copy with $m\ge g^6$ and a direction $r$.

Suppose the projection is monotone on each tile with slope of magnitude at least $s$, and each level has at most $U$ crossings of each kind. An interval of radius $AL_i$ meets the images of at most
\[
 4U(1+A/s)
 \numberthis\label{eq:grid}
\]
tiles. Indeed, enlarge the interval by $sL_i$ on each side. Each such image covers at least $sL_i$ of the enlarged interval, and almost every point is covered at most $2U$ times.

In the projection, \eqref{eq:strip} has radius $8mL_i$. For $i<j$ apply \eqref{eq:grid} with $U=1$ and $s=1/4$.

At stage $j$ an interval of radius $L_j$ meets the images of only $O(1)$ of the new segments, including their insertions. For $j=0$ we have just two halves. Otherwise the preceding projection was decreasing with slope of magnitude at least $1/4$, and stage $j$ changes it by $O(L_{j-1})$. Hence all relevant points lie in a time interval of length $O(L_{j-1})$, meeting only $O(1)$ old tiles.

We claim that after the insertions only $O(gF_{m'}Q)$ tiles meet this interval in projection. This is clear for $j=0$. Consider a smaller copy with centre $c'$. If $|r-c'|>W'$, its projection before division by $\kappa$ is monotone with slope of magnitude at least $W'/3$. This gives $O(g)$ tiles since $\kappa/W'\le4g$.

If $|r-c'|\le W'$, then $|z_j|\le W'/\kappa\le1/g$. By \eqref{eq:avoid} we have $q>n/\sqrt m$, hence also $q_*>n/\sqrt m$. This is where the choice of the size $m'$ is used. We have
\[
 m'Q_{m'}=\max\!\left(m',\frac{(m')^2q_*}{n}\right)\le Q,
\]
since $Q>\sqrt m$ and $(m')^2\le m$. Before division by $\kappa$, the interval has radius $\kappa L_j$. Cover it by $O(g)$ intervals of radius $W'L_j$ and apply the induction hypothesis in the smaller copy. This proves the claim. Covering the interval of radius $8mL_j$ by $O(m)$ intervals of radius $L_j$ proves \eqref{eq:strip} at $j$.

If $j=m$ we are done. Otherwise the next stage changes the projection by $O(L_j)$. By the claim only $O(g F_{m'}Q)$ old tiles can contribute to the crossings of a given level, and each contributes at most three. Thus $U_{j+1}\ll gF_{m'}Q$. At each further stage $U_i\ll U_{i-1}$ by the same argument using \eqref{eq:grid}, since the preceding slopes have magnitude at least $1/4$. Use this estimate as long as $z_i<100g$. There are only $O(g)$ such stages, so the total factor is $\exp(O(g))$.

For all remaining stages use Lemma~\ref{lem:step}. At the preceding stage the projection is monotone on every tile, so \eqref{eq:strip} at that stage gives $U_{i-1}\le F_m mQ\le n^6$ as required, since $Q\ll n^3$ and $F_m=n^{o(1)}$. Set $Y_i=U_i/z_i$. Multiplying the coefficient in \eqref{eq:step} by $z_{i-1}/z_i=1-\Delta/z_i$ cancels the term $\Delta/z_i$, giving
\[
 Y_i\le \left(1+\frac{C'}{g z_i}\right)Y_{i-1}+\frac{g^4 Q}{z_i}.
\]
The gaps $z_i$ increase by at least $3/4$, so $\sum 1/z_i=O(\log n)=O(g^2)$ over these stages. The product of the multipliers is at most $\exp(O(g))$ and the added terms sum to $O(g^6 Q)$. Including the initial estimate gives
\[
 U_i\le \exp(O(g))F_{m'} Q z_i\qquad(i>j).
\]
The calculation through stage $i$ uses \eqref{eq:strip} only at earlier stages. Applying \eqref{eq:grid} with $s=z_i/2$ and $A=8m$ now gives at most $\exp(O(g))F_{m'}mQ$ tiles since $z_i\le 3m$. Taking $C_0$ sufficiently large in $F_m=e^{C_0g}F_{m'}$ proves the lemma.
\end{proof}

\section{Rounding the graph}
\label{sec:rounding}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $H$ be the completed polygon and recall that $M=n^2$. At the multiples of $M$ choose independent uniform offsets in $[-M/32,M/32]$ and interpolate linearly between them to obtain a function $V$. On each interval of this mesh, with $x$ denoting distance from its left endpoint, put
\[
 S_t=\left\lfloor H(t)+E(t)+V(t)+\frac{x(M-x)}{16M}\right\rfloor
 \qquad(t=0,1,\ldots,T).
\]
The offsets spread out the heights, and the parabola prevents too many points in one interval from lying on a line. Both additions have Lipschitz constant at most $1/16$. Since the slopes of $H$ are in $[1/5,4/5]$, the differences $S_{t+1}-S_t$ are zero or one.

A line through two of the points $(t,S_t)$ has equation $y=rt+\beta$ with $r=p/q\in[0,1]$ reduced, $q\le T$, $\beta\in q^{-1}\mathbb Z$ and $|\beta|\le4T$. There are fewer than $T^5$ such candidate lines. For each line only one residue class of times modulo $q$ can give a point on it. Put $h=\lceil C_1 F_n n\rceil$ for a sufficiently large absolute constant $C_1$. We show that with positive probability every line contains at most $2h$ points.

First consider $q\le e^n$. Fix $H$ and $E$, leaving only the offsets random. A point on the line requires $|H(t)+E(t)-rt-\beta|\le M$. In the initial copy $W=1$ and $Q_n=q_*\le 2\min(q,M)$ in this range. Thus Lemma~\ref{lem:strip} leaves $O(F_n n\min(q,M))$ possible mesh intervals, since each tile of the last stage has length between $M$ and $2M$.

There are at most $1+M/q$ eligible times in a mesh interval. The nearer offset has interpolation coefficient at least $1/2$, so each time has probability at most $32/M$ of giving a point on the line. Thus the expected number of points on the line is
\[
 O\!\left(F_n n\min(q,M)\left(1+\frac Mq\right)\cdot\frac1M\right)=O(F_n n).
\]

In any one mesh interval there are deterministically at most $D=Cn$ points on the line. Indeed $H$ has at most three linear pieces there, $V$ is linear and the variation of $E$ is less than one. On each piece a hit requires a quadratic with leading coefficient $-1/(16M)$ to lie in an interval of length two. Completing the square shows that this can hold at only $O(\sqrt M)$ integer times. For $q>M$ we may take $D=2$ by the residue condition.

Assign shared endpoints just once and separate the mesh intervals according to the parity of their indices. Within each class the counts are independent since the intervals use disjoint pairs of offsets. Let $Z$ be their sum in one class and $\mu$ its mean. Using $e^{x/D}\le1+(e-1)x/D$ for $0\le x\le D$ and multiplying the expectations gives
\[
 \mathbb P(Z>h)\le\exp\!\left(\frac{(e-1)\mu-h}{D}\right)\le(nq)^{-100}.
\]
For the last inequality use $F_n/\log n\to\infty$ when $q\le M$, and $D=2$ when $M<q\le e^n$.

Each bad event uses at most $O(F_n n M)<n^{12}$ offsets. An offset affects only two mesh intervals. For a fixed slope these give $O(Mq)$ possible intercepts, since $H(t)+E(t)-rt$ varies by $O(M)$ there. There are at most $2q$ slopes of denominator $q$. We can therefore condition the offsets by Lemma~\ref{lem:local} so that all the required bounds for $q\le e^n$ hold.

Now fix a line with $q>e^n$ and consider the whole construction, including the conditioning of the offsets. We will use a perturbation on a mesh fine enough that the eligible times use disjoint random values.

Stop before the first round with $\lambda<q/4$. Such a round exists since the first scale is $T/2$ and the last input scale is at most $200nM$. We have $\lambda\ge q/(800n)$. Fix the entire history up to this point. We claim that only $n^{O(\log g)}$ eligible times can still give a hit, regardless of all later choices.

To see this, start in the initial copy and consider its tiles just before the stage now in progress. If that stage is waiting for its smaller copies to finish, use the tiles from before it started. On such a tile of scale $L\ge\lambda$, every later polygon has the same endpoints and slopes in $[0,1]$, so the height can change by at most $2L$. The remaining perturbation and rounding change it by at most $2n^{-100}\lambda+M<L$. Thus it suffices to retain tiles meeting the strip of radius $3L$ about the line with the known part of $E$ included. Lemma~\ref{lem:strip} applies since we may set the remaining perturbation to zero. Covering this strip by $O(1/W)$ strips of radius $WL$ leaves at most $n^{12}$ tiles.

Each retained tile leads to at most three smaller copies. Repeat the argument in them until reaching the inputs of the current round. There are $O(\log g)$ generations. By \eqref{eq:scales} each surviving input has length at most $n^{O(\log g)}\lambda$ and only one residue class modulo $q$ is eligible. This proves the claim.

Fix $h$ distinct times from this set, if there are that many. Compare the remaining random choices with an experiment in which all later starts, perturbations and offsets are drawn by the same rules but without any further conditioning. For events concerning the $h$ final heights, the actual conditional probability is at most twice the probability in this independent experiment.

Indeed, in each round we need only follow the tiles containing those times. Keep their endpoints, the parameters of the copies containing them and all perturbations. At most $h$ starts determine which tiles to follow next and their data, since all refinements are local and preserve endpoints. At a shared endpoint choose one side consistently. Given the entire past, Lemma~\ref{lem:local} bounds the law of these starts by $\exp(h/n^{40})$ times their original law. The original law and the update of the data depend only on the retained information. Averaging over the rest of the past therefore preserves this bound.

The perturbations have their original law in both experiments. At the end we need at most $2h$ offsets, to which the same lemma applies. Each conditional bound holds for expectations of nonnegative functions as well as probabilities. Applying it successively from the last round back to the stopping point costs a factor of at most $\exp(O(n^2h/n^{40}))<2$, since $h=n^{1+o(1)}$.

In the independent experiment consider the perturbation on the mesh $\lambda\mathbb Z$ in the first round after stopping. The $h$ selected times differ by at least $q>4\lambda$. Each has its own nearest mesh point, with interpolation coefficient at least $1/2$, and none of these mesh points affects another selected time. In this experiment the polygon and final offsets are independent of these values. Conditioning on all other choices, the probability that all $h$ times give hits is at most $(C n^{100}/\lambda)^h$.

Summing over the choices of $h$ eligible times and using the comparison, the probability of at least $h$ hits on the line is at most
\[
 2\left(n^{O(\log g)}\cdot\frac{C n^{101}}{q}\right)^h\le e^{-nh/2}.
\]
This holds for every history at the stopping point. We may therefore average over that history separately for each line and sum over the fewer than $T^5$ candidate lines. The sum is less than one since $\log T\ll n^2$ and $h/n\to\infty$.

We have found a choice with at most $2h$ points on every line. Subtracting $S_0$ from all heights and applying the linear change of coordinates in Section~\ref{sec:construction} gives a north-east path of $T$ steps. By \eqref{eq:length} and the definition of $F_n$ we have $\log T\ge n^{2-o(1)}$ and $2h=n^{1+o(1)}$. It suffices to consider $0<\varepsilon<1$. Take $n=\lfloor k^{1-\varepsilon/4}\rfloor$. Then $2h<k$ and $\log T\ge k^{2-\varepsilon}$ for all sufficiently large $k$, as required.
\end{proof}

\end{document}